\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,array}
\definecolor{deep}{HTML}{103947}
\definecolor{sea}{HTML}{006760}
\definecolor{rust}{HTML}{A84428}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Enyan Li},
 pdfkeywords={Cellular automata, Sardine Cellular Automata, quotient, propagation, finite seeds},
 pdftitle={Sardines on a Lattice V - Four Ways Out}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\mathcal N}
\newcommand{\e}{\mathsf E}
\newcommand{\n}{\mathsf N}
\newcommand{\A}{\mathsf A}
\newcommand{\C}{\mathsf C}

\newcommand{\ce}[1]{\lceil #1\rceil}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\project}{\href{https://github.com/williamarendt/sardines-on-a-lattice}{\texttt{github.com/williamarendt/sardines-on-a-lattice}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\brk}{\clearpage}
\newcommand{\whole}{M_{\infty}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{rust}\sffamily\small\bfseries SARDINE CELLULAR AUTOMATA\quad / \quad PAPER V}\par
\vspace{7pt}
\noindent{\color{deep}\fontsize{30}{35}\selectfont\bfseries Sardines on a Lattice V\par}
\noindent{\color{deep}\Large Four Ways Out\par}
\vspace{9pt}
\noindent{\sffamily\large\bfseries Enyan Li}\par
\nobreak\vspace{1.5pt}
\noindent{\small\sffamily East China Normal University, Shanghai\quad
\href{mailto:lienyan6@gmail.com}{lienyan6@gmail.com}}\par
\smallskip\noindent{\color{sea}\rule{\linewidth}{0.7pt}}
\begin{abstract}
A hole on a line can stand for an entire sloping line of holes in the plane. How many of those holes must we keep to preserve the speed of the front? We classify all sitewise copies that commute with the four-neighbour Sardine updates on the line and on the square grid. Up to lattice symmetries and translation of the labels, the only numbering is $x+2y$. For eleven of the twelve line rules, every nonempty finite segment of the copied hole has the same projected speed as the whole fibre. For the twelfth, the fibre travels at speed $5/2$, while every finite seed has upper speed at most $9/4$. A segment of length $L$ first falls behind at tick $2\ce{L/2}+1$. An exact intersection rule explains this first loss. Later gains can persist, and the limiting speed of a finite segment remains open.
\end{abstract}
\begingroup\small
\noindent{\sffamily\bfseries\color{sea}Research process}\enspace
Enyan Li proposed the model and directed the investigation. ChatGPT 6.3 Astra contributed to the mathematical arguments, computations, illustrations and writing.
\par\endgroup

\section{How much of a line do we need?}\label{sec:start}
At tick 32 the three fronts in Figure~\ref{fig:three} have reached 80, 74 and 65. Two ticks earlier the middle front was nine units ahead of $2t$. Now it is ten ahead. At the next tick that extra unit will disappear. One tick later the lead will reach ten again and never fall below it.
\begin{figure}[h]
\centering
\includegraphics[width=\linewidth]{three.pdf}
\caption{Three starts with the same four exits, seen in the same window at tick 32. Dark sites are occupied. Gold marks holes with maximal $x+2y$. We start by emptying the whole fibre $x+2y=0$, eighteen consecutive sites on it, or just the origin. Circles locate the finite fronts.}\label{fig:three}
\end{figure}

\noindent{\small\sffamily\color{sea}\textbf{Code and experiments}\quad\project}\par
\brk
\linespread{1.09}\selectfont
\subsection{The two seas}
We use the update of Paper~I \cite{I} with four possible destinations. On the line let $\NN_1=\{-2,-1,1,2\}$. In the plane let $\e=(1,0)$ and $\n=(0,1)$, with north pointing up, and put $\NN_2=\{\pm\e,\pm\n\}$. In either case a table $\varphi$ assigns the counts $1,2,3,4$ bijectively to the four neighbours. We write it in increasing order of count.

For the set $B$ of occupied sites let $n_B(z)=\abs{(z+\NN)\cap B}$. The next occupied set is
\begin{equation}\label{eq:update}
 \{z:n_B(z)=0\}\ \cup\
 \{z+\varphi(n_B(z)):z\in B,\ n_B(z)>0\}.
\end{equation}
Every site updates simultaneously. Arrivals merge. A site with no occupied neighbours is occupied at the next tick, even if it was empty. Write $G_f$ for the line update with table $f$ and $F_\varphi$ for the plane update.

\subsection{One missing label}
Consider the numbering $\pi(x,y)=x+2y$. From any site the increments to the east, north, west and south are $1,2,-1,-2$. A line configuration $b$ gives a plane configuration by assigning $b(\pi(z))$ to site $z$.
\begin{figure}[h]
\centering
\includegraphics[width=.97\linewidth]{fibres.pdf}
\caption{The green sites all read the same bit. The four neighbours of the central green site read the four highlighted labels on the line. Every other green site reads those same neighbours.}\label{fig:labels}
\end{figure}

If the exits match under $\pi$, the neighbour count and all incoming signals agree with the corresponding line calculation. Starting with a hole at label zero therefore tests a whole infinite fibre. An observer who instead removes just one site of the plane has made a different experiment.

Paper~III \cite{III} asked what the total number of holes reveals. Paper~IV \cite{IV} compared patterns with identical upper edges. Here the observable is the largest label of any hole. We first allow an arbitrary numbering and ask whether the dynamics forces Figure~\ref{fig:labels}. We then hold the numbering fixed and vary how much of the green fibre is empty.

\subhead{The exceptional table}
The exits in Figure~\ref{fig:three} are south, north, west and east, in that order. The northward signal requires exactly two occupied neighbours. A westward signal from a site with three occupied neighbours decides whether a gain at the front can be repeated.
\brk
\section{Which copies work?}\label{sec:copies}
For a map $p:\Z^2\to\Z$, define $(L_p b)(z)=b(p(z))$. We ask about this specific operation of copying a single bit to each site. No regularity or surjectivity of $p$ is assumed.

\begin{theorem}[Rigidity of the numbering]\label{th:copy}
The identity $F_\varphi L_p=L_pG_f$ holds for every binary configuration on the line if and only if
\[
 p(x,y)=ax+by+c,\qquad \{\abs a,\abs b\}=\{1,2\},
 \qquad p(\varphi(k))-c=f(k)\quad(1\le k\le4)
\]
for integers $a,b,c$.
\end{theorem}
\begin{proof}
Fix $z$ with label $j$. Occupy only the line site $j+d$, where $d\in\NN_1$. This fish stays put. Site $j$ has a neighbour but receives nothing. If label $j+d$ were absent from the neighbours of $z$, the zero-count rule would occupy $z$. Thus each of the four labels $j+d$ occurs exactly once around $z$.

It follows that $p$ equals the average of its four neighbours. The difference $p(z+\e)-p(z)$ also satisfies this mean value equation and takes values in a finite set. At a point of maximum all four neighbours must attain the same maximum. Connectivity makes the difference constant. The northward difference is constant by the same argument. This proves the asserted affine form and shows that $p$ is onto.

For such a numbering the plane rule on copied configurations induces the line table $g(k)=p(\varphi(k))-c$ by \eqref{eq:update}. As $L_p$ is injective we have $G_g=G_f$. To recover a table from its update, test whether zero is occupied after one tick. For $d=1,2$ the following are the only possibilities for a successful test.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Initially occupied sites & Zero occupied at the next tick iff\\
\midrule
$\{0,-d\}$ & $f(1)=d$\\
$\{0,-d,-d-2\}$ & $f(2)=d$\\
$\{0,-2,-3,-4\}$ & $f(3)=2$\\
$\{0,-1,-2,-3\}$ & $f(3)>0$\\
\bottomrule
\end{tabular}
\end{center}
In the last test both possible sources see three occupied neighbours. In the first three tests only one source can reach zero. Reflecting the tests gives the negative exits. The fourth exit is forced by bijectivity. Thus $g=f$. Conversely, the neighbour labels, counts, arrivals and zero-count events match under the stated conditions.
\end{proof}

\subhead{What passes to a quotient}
The copied states are exactly those invariant under translation by $(b,-a)$. This is the usual quotient construction for a shift \cite{CC}. Injectivity of $L_p$ preserves the least temporal period and the first time a periodic orbit is entered. The same direct calculation works modulo $n$ on an $n$-ring and an $n\times n$ torus for $n\ge5$, when all four neighbours remain distinct. We only use the forward construction on finite tori.
\brk
\section{Twelve rules and five front laws}\label{sec:class}
Fix $\pi(x,y)=x+2y$ and denote the site with label $m$ at height $r$ by
\[
             z(m,r)=(m-2r,r).
\]
Write every plane direction by its increment under $\pi$. Thus $( -2,2,-1,1)$ means $( -\n,\n,-\e,\e)$. Reflection of the line lets us impose $f(4)>0$. This leaves $4!/2=12$ tables. On the square, rotations and reflections act freely on the oriented tables and give $4!/8=3$ classes. Each square class supplies four of the twelve choices when the direction of measurement is retained.

Let $H_t$ be the set of holes at tick $t$. We start with $H_0=\{z(0,r):r\in S\}$ and measure
\[
 M_S(t)=\sup\{\pi(h):h\in H_t\},\qquad \sup\varnothing=-\infty.
\]
Write $\whole$ for $S=\Z$ and $M_L$ for $S=\{0,\ldots,L-1\}$, $L\ge1$. These starts always have a front. Speed is measured in labels per tick. Distances along the Euclidean normal are smaller by a factor of $\sqrt5$.

\begin{theorem}[Front classification]\label{th:main}
The following table holds for $t\ge1$. In the third row the whole fibre and single hole have value $2$ at tick one and use the displayed formula from tick two. All initial values are zero.
\begin{center}\small
\upshape
\begin{tabular}{@{}lcccc@{}}
\toprule
Condition or table & Number & Whole fibre & One hole & $L\ge2$\\
\midrule
$f(4)=2$ & 6 & $4t$ & $4t$ & $4t$\\
$f(4)=1,\ f(1)=2$ & 2 & $3t$ & $3t$ & $3t$\\
$f(4)=1,\ f(3)=2$ & 2 & $3t-2$ & $3t-2$ & $3t-1$\\
$\C=(-1,2,-2,1)$ & 1 & $2t+1$ & $2t+1$ & $2t+1$\\
$\A=(-2,2,-1,1)$ & 1 & $2t+\ce{t/2}$ & \multicolumn{2}{c}{bounds below}\\
\bottomrule
\end{tabular}
\end{center}
For $\A$, put $K=\ce{L/2}$ and $D_L(t)=M_L(t)-2t$. Then
\begin{equation}\label{eq:main}
 \min\{\ce{t/2},K\}\le D_L(t)\le
 \min\left\{\ce{t/2},\left\lfloor\frac{2t+3L+3}{8}\right\rfloor\right\}.
\end{equation}
The first strict inequality $M_L(t)<\whole(t)$ occurs at $2K+1$.
\end{theorem}

\subhead{Where can a new hole appear?}
Let $d=\varphi(4)$ be the default direction. If a target's source in direction $-d$ and its four neighbours are all occupied, the target gets a signal. Consequently
\begin{equation}\label{eq:default}
 H_{t+1}\subseteq H_t+d+\{0,\e,-\e,\n,-\n\}.
\end{equation}
This gives a one-step upper bound of four labels when $d=\n$ and three when $d=\e$. Sections~\ref{sec:east}--\ref{sec:perm} determine when the bound is attained and complete the proof of Theorem~\ref{th:main}.
\brk
\section{The first ten tables}\label{sec:east}
\subsection{Eight tables attain the geometric bound}
Suppose $h$ is a hole of maximal label $m$. When $d=\n$, the target $h+2\n$ loses its default signal because $h+\n$ sees $h$. The three other sources and all their neighbours are above label $m$, so they send north. The target has occupied neighbours. It becomes a hole of label $m+4$.

When $d=\e$ and $\varphi(1)=\n$, take the target $h+\e+\n$. Its west source sees $h$ and cannot send east. Its south source $h+\e$ has at least two occupied neighbours, of labels $m+2$ and $m+3$, so it cannot send north. The other two sources send east. This gives $m+3$. Iterating proves the first two rows.

\subsection{Two tables for which a segment gets ahead}
Now $d=\e$ and $\varphi(3)=\n$. At tick one every possible target of label 3 has the form $h+\e+\n$ with $h\in H_0$. Its south source sees exactly one hole and fills it. The maximum is at most 2.

For the whole fibre we can work on the line. At tick one the missing labels are $\{-1,2\}$. At tick two they are $\{-2,1,2,3,4\}$ for $(-2,-1,2,1)$ and $\{1,2,3,4\}$ for $(-1,-2,2,1)$. Once the two highest consecutive labels $m,m-1$ are both missing, so are $m+3,m+2$ at the next tick. Both default signals fail. The first possible northward source at $m+1$ lacks two neighbours and the second, at $m$, is itself missing. All more distant sources retain the default direction.

For a single plane hole the first holes are $(1,0),(2,0),(1,-1)$. The only candidate of label 5 at tick two is $(3,1)$, which gets a signal from $(3,0)$. Thus the one-hole upper bound is $3t-2$ for $t\ge2$. For $L\ge2$ the first-tick estimate gives $3t-1$.

\subhead{Where the extra unit comes from}
The first two diagonals perpendicular to $(1,1)$ already contain witnesses for these upper bounds. At time $t$ all holes of a finite segment satisfy $x+y\le2t$ by \eqref{eq:default}.
\begin{figure}[h]
\centering
\includegraphics[width=.94\linewidth]{diagonals.pdf}
\caption{At tick 6 the two diagonals $a,b$ have sums $x+y=12,11$. The horizontal scale is height $y$. Large marks are holes. The last hole on $b$ has label 16 on the left and 17 on the right.}\label{fig:end}
\end{figure}
\brk
\subsection{Following the two diagonals}\label{sec:diag}
Let $a(y)$ and $b(y)$ be the hole indicators at height $y$ on $x+y=2t$ and $2t-1$, respectively. A prime denotes the corresponding diagonal at the next tick. Square brackets give the truth value of a statement. Directly from the two possible incoming directions,
\begin{align}
 a'(y)&=(a(y)\lor a(y-1))\land [a(y-1)=a(y-2)],\label{eq:a}\\
 b'(y)&=(a(y)\lor b(y)\lor b(y-1))\notag\\
      &\hspace{12mm}\land\big(a(y-1)\lor [b(y-1)=b(y-2)]\big).\label{eq:b}
\end{align}
In both lines the first factor is loss of the default eastward signal. The northward source can fill the target only when occupied and missing exactly one neighbour. On the first diagonal that source is outside the old support. On the second its hole indicator is $a(y-1)$. The two neighbours in question are precisely the pair in brackets. The remaining sources send east and zero-count births are impossible.

Initially $a$ has support $\{0\}$ and keeps it. The support of $b$ initially is empty for one hole and $\{1\}$ for $L\ge2$. After one tick it is $\{0\}$ or $\{0,1\}$. Substitution into \eqref{eq:b} shows that every interval $[0,j]$ with $j\ge0$ becomes $[0,j+1]$. The rightmost height on $b$ therefore gives label $2t-1+(t-1)$ or $2t-1+t$. The point on $a$ has label $2t$. Taking the larger label gives the third row of the classification. For a single hole at tick one it is $a$ that wins.

\section{The last two tables}\label{sec:local}
Both $\A$ and $\C$ send east at count four and north at count two. They exchange west and south. We need just three output layers to see what that exchange does.

Suppose all current holes have labels at most $m$. We allow slack in this bound. Write $X,Y,Z,T$ for the hole indicators on labels $m,m-1,m-2,m-3$, as functions of height $r$. Thus $Y(r)=1$ means $z(m-1,r)$ is empty. In a formula at $r$ we use $Y_j=Y(r-j)$ and $Y=Y(r)$, and likewise for the other letters. Denote the next indicators at labels $m+3,m+2,m+1$ by $P,U,V$. Then
\begin{align}
 P(r+1)&= X\land\neg Y_1,\label{eq:P}\\
 U(r)&=(X\lor Y_1)\land(X_1\lor\neg Y_1\lor\neg Z_2),\label{eq:U}\\
 V(r)&=(X\lor Y\lor Z_1)\land\big(Y_1\lor[X_1+Z_1+T_2\ne2]\big)\land B,\label{eq:V}
\end{align}
where $B=\neg X_1$ for $\A$ and $B=1$ for $\C$. Sums inside brackets are integer sums.

The single factor $B$ is the only difference here. It can change the third layer at one tick, then the second layer at the next, and finally the outermost layer.
\brk
\subsection{Reading the three equations}
The western source fails to send east under the respective conditions $X$, $X\lor Y_1$ and $X\lor Y\lor Z_1$. The source immediately south must be occupied and lack precisely two neighbours to send north. For $P(r+1)$ it sees potential holes $X,Y_1$. For $U(r)$ it has indicator $X_1$ and sees $Y_1,Z_2$. For $V(r)$ it has indicator $Y_1$ and sees $X_1,Z_1,T_2$.

In all three layers the northern source is unaffected. The eastern one can see at most one hole, and only for $V(r)$, where the possible hole is $X_1$. With three occupied neighbours the source sends west under $\A$ and south under $\C$. This accounts for $B$. At least one neighbour of each target is occupied, so this list exhausts the ways of filling it.

\subhead{Watching the difference travel}
Start with the whole fibre. At tick one, read the three layers from label 3 down to label 1. Each is constant along its length. The triples are $(1,1,0)$ for $\A$ and $(1,1,1)$ for $\C$. At tick two, neither reaches label 6. On labels 5 and 4 the pairs are $(1,0)$ and $(1,1)$, respectively. Equation~\eqref{eq:P} now separates the two fronts. At tick three $\A$ reaches label 8 and $\C$ misses it.

\subsection{The table that advances two labels per tick}
\begin{proposition}\label{prop:C}
For $\C=(-1,2,-2,1)$ the whole fibre and every nonempty finite segment have maximum $2t+1$ at all $t\ge1$.
\end{proposition}
\begin{proof}
Use $m=2t+1$. At tick one $X$ has support $S+1$, $Y$ has support $S$ and $T$ vanishes everywhere. Indeed $T$ is then label zero. Above each initial hole the northern source has count three and sends south, while all remaining sites of label zero get their default signal. We maintain
\begin{equation}\label{eq:Cinv}
 X(r)\Rightarrow Y(r-1),\qquad
 X(r)\land\neg Y(r)\Rightarrow\neg T(r-1).
\end{equation}
The first implication kills $P$, so the next two leading layers are $U,V$.

Assume $U(r)=1$. By \eqref{eq:Cinv} and \eqref{eq:U}, $Y_1=1$ and $X_1\lor\neg Z_2$ holds. We need $V(r-1)=1$. Its first factor holds by $Y_1$. If $Y_2=1$ the southern source is empty. Otherwise $X_1=0$, so $Z_2=0$. The second implication in \eqref{eq:Cinv} at $r-2$ rules out $X_2=T_3=1$. Thus $X_2+Z_2+T_3$ cannot be two. This proves the first implication for the new layers.

If also $V(r)=0$, then $X(r)=0$ by \eqref{eq:V} and $Y_1=1$. The next fourth layer at height $r-1$ has label $m-1$. Its northern source at $z(m+1,r)$ sees precisely one hole, namely $Y_1$, and sends south. This proves the second implication.

For the whole fibre $X,Y$ stay identically one. For a finite segment $x\le2t$, with $(2t,0)$ always empty. Indeed its successor two steps east loses its default signal and no other source can reach it. Hence $Y(0)=1$ and $Z(-1)=0$, giving $U(1)=1$ at every step. The upper bound is attained.
\end{proof}
\brk
\section{Every other tick, an intersection}\label{sec:odd}
We now fix $\A=(-2,2,-1,1)$ for the rest of the front analysis. At odd times a simple intersection of two translates gives the next extreme layer.
\begin{theorem}[The outer layer]\label{th:odd}
Let $S\subseteq\Z$ be arbitrary. Every hole has label at most $B(t)=2t+\ce{t/2}$. At $t=2k-1$, the heights on the layer with label $B(t)=5k-2$ form the set
\begin{equation}\label{eq:odd}
 X_k=\{r+k:r,r-2,\ldots,r-2(k-1)\in S\}.
\end{equation}
The formula permits an empty layer.
\end{theorem}
\begin{proof}
At an odd tick use $m=B(t)$ and the layer notation of Section~\ref{sec:local}. We maintain
\begin{equation}\label{eq:Ainv}
 X(r)=1\ \Longrightarrow\
  Y(r-1)=1,\quad Z(r)=0,\quad Y(r+1)=X(r+2).
\end{equation}
At tick one the supports of $X,Y$ are $S+1,S$ by \eqref{eq:P}--\eqref{eq:U} at tick zero. The westward replacement in \eqref{eq:V} gives $Z(r)=0$ if $X(r)=1$. Thus \eqref{eq:Ainv} holds.

The first condition gives $P=0$. The even tick has bound $m+2$, with first two indicators $U,V$. Its successor has bound $m+5$ by \eqref{eq:default}. Denote this next odd picture by stars. Equation~\eqref{eq:P} gives
\[
 X^*(r+1)=U(r)\land\neg V(r-1).
\]
If $X(r-2)=1$, the last factor in \eqref{eq:V} kills $V(r-1)$. Now $Z(r-2)=0$ and $Y(r-1)=X(r)$ by \eqref{eq:Ainv}, so $U(r)=X(r)$.

Suppose instead $X(r-2)=0$ and $U(r)=1$. Then $Y(r-1)=1$ and either $X(r-1)=1$ or $Z(r-2)=0$. In the first case $Y(r-2)=1$. In the second case at most one of the three counted holes in \eqref{eq:V} at $r-1$ is present. Hence $V(r-1)=1$ in either case. We have proved
\begin{equation}\label{eq:intersect}
 X^*(r+1)=X(r)\land X(r-2).
\end{equation}

It remains to propagate all three conditions. If $X^*(s)=1$, then $U(s-1)=1$ and $V(s-2)=0$. Applying \eqref{eq:U} and \eqref{eq:V} to the even picture gives $Y^*(s-1)=1$ and $Z^*(s)=0$. By \eqref{eq:intersect}, $X(s-1)=1$, so $V(s)=0$ by westward replacement. Hence $Y^*(s+1)$ and $X^*(s+2)$ both equal $U(s+1)$. This closes the induction.

In set notation, with $E+a=\{e+a:e\in E\}$, equation~\eqref{eq:intersect} says
\[
 X_{k+1}=(X_k+1)\cap(X_k+3).
\]
Since $X_1=S+1$, iterating gives $X_k=\bigcap_{j=0}^{k-1}(S+k+2j)$. Membership of a height $r+k$ is precisely the test in \eqref{eq:odd}.
\end{proof}
\brk
\subsection{What the intersection remembers}
For a segment each intersection removes one candidate from each surviving parity class. In particular,
\begin{equation}\label{eq:segment}
 X_k=[3k-2,L+k-1]\cap\Z,\qquad \abs{X_k}=\max(0,L-2k+2).
\end{equation}
We interpret an inverted interval as empty. For the whole fibre the odd layers are full. The intervening even layer is also full by \eqref{eq:U}. This proves $\whole(t)=B(t)$.
\begin{figure}[h]
\centering
\includegraphics[width=.97\linewidth]{parity.pdf}
\caption{Seven consecutive holes. Each row shows the layer at the bound $m=B(t)$. Circles and squares follow the even and odd starting heights $r$ in \eqref{eq:odd}. Small dots are occupied. At tick 9 no hole reaches this layer. There are still holes below it.}\label{fig:parity}
\end{figure}

\subhead{How few holes suffice?}
To hit the extreme layer at tick $2k-1$ one needs at least $k$ initial holes. With exactly $k$, the initial heights must form an arithmetic progression of step two, and every such progression works. If the holes have to be consecutive, the minimum is $2k-1$. For example, $0,2,4,6,8$ reach label 23 at tick nine. The seven holes in Figure~\ref{fig:parity} do not.

\subhead{Leaving one fish behind}
Let $S=\Z\setminus\{0\}$. The heights absent from the otherwise full extreme layer at tick $2k-1$ are exactly $k,k+2,\ldots,3k-2$. The largest label is unchanged at every tick. At even ticks this also follows by taking a point far enough along the fibre that the missing input cannot affect it.

\subhead{Periodic and random deletions}
Suppose $S$ is periodic modulo $n$. It hits every odd extreme layer exactly when $S\bmod n$ contains an entire orbit of addition by two. Indeed a progression of length $n/\gcd(n,2)$ already visits such an orbit. For odd $n$ the entire fibre must be empty. For even $n$ one complete parity class suffices.

If each site of the original fibre is emptied independently with probability $p\in(0,1)$, each specified site of the odd extreme layer is empty with probability $p^k$. Yet almost surely every odd extreme layer is reached. For fixed $k$, infinitely many disjoint candidate progressions give independent trials, and we may intersect the resulting probability-one events over all $k$.
\brk
\section{A bound that detects finite seeds}\label{sec:tilt}
The intersection law locates the last possible layer. Once this layer is empty, it says little about how closely the others follow. We change the direction in which we measure the holes.

\begin{theorem}[A tilted bound]\label{th:tilt}
For any finite nonempty $H_0$ in the plane, let $W=\max_{H_0}(3x+5y)$ and $d_0=\min_{H_0}(x-y)$. Under $\A$ every hole at tick $t$ satisfies
\begin{align}
 3x+5y&\le 6t+W+2,\label{eq:weight}\\
 8(x+2y)&\le18t+3W+6-d_0.\label{eq:bound}
\end{align}
In particular, the upper projected speed is at most $9/4$.
\end{theorem}
\begin{proof}
Translate the picture west by $2t$ and write $z=(x-2t,y)$, $q(z)=3z_x+5z_y$, $Q=W+2$. Let $h(z)$ indicate a hole in this frame and $h'$ indicate one after a further tick and translation. Set $\delta=\n-\e$ and $\nu=2\e-\n$. They have weights 2 and 1. We claim
\begin{equation}\label{eq:pair}
 h(z)=1\ \Longrightarrow\ q(z)\le Q,\qquad
 h(z)=1,\ q(z)>Q-2\ \Longrightarrow\ h(z-\delta)=1 .
\end{equation}
Initially both hold. Given the old bounds, \eqref{eq:default} allows an increase of at most two in $q$. For $q(z)\ge Q-3$ put $h_j=h(z-j\delta)$. We have
\begin{equation}\label{eq:weighted}
 h'(z)=(h_0\lor h_1\lor h(z+\e))\land
             (h(z+\nu)\lor\neg h_1\lor\neg h_2).
\end{equation}
In old coordinates the target is $z+2\e$. Only $z,z-\delta,z+\e$ can spoil the default signal. The southern source at $z+\nu$ can see holes only at $z-\delta,z-2\delta$. The eastern source and its neighbours have weight at least $q(z)+4>Q$. The northern source is unaffected as well. This proves the formula.

For $q(z)>Q$, the first factor forces $h_1=1$, hence $h_2=1$ by the old pairing. The second factor then fails. For $q(z)=Q-1,Q$, a new hole again requires $h_1=1$, by the first factor and the old pairing. Apply \eqref{eq:weighted} at $z-\delta$. Its first factor holds. If $h_2=0$ the second holds too. Otherwise $h'(z)=1$ forces $h(z+\nu)=1$, so the old pairing gives $h(z-\delta+\nu)=1$. This proves \eqref{eq:pair} at the next tick.

Returning to the original frame gives \eqref{eq:weight}. Each of the five displacements in \eqref{eq:default} has nonnegative increment in $x-y$ when the default is east. Thus $x-y\ge d_0$. The identity
\[
           8(x+2y)=3(3x+5y)-(x-y)
\]
gives \eqref{eq:bound}. Any easternmost hole has a successor two cells east, so the finite front always exists.
\end{proof}
\brk
\section{A permanent gain}\label{sec:perm}
For a segment, $W=0$ and $d_0=-3(L-1)$. Together Theorems~\ref{th:odd} and~\ref{th:tilt} prove the upper bound in \eqref{eq:main}. To prove its lower bound we track a single site from each nonempty odd extreme layer.

\begin{proposition}\label{prop:permanent}
For $1\le k\le K=\ce{L/2}$, the site
\[
             z_k=(-5k+4,3k-2)
\]
in the translated frame is empty at every tick $t\ge2k-1$.
\end{proposition}
\begin{proof}
By \eqref{eq:segment} the lowest height in that layer is $3k-2$. At tick $2k-1$ this gives exactly $z_k$ in the translated frame. Since $q(z_k)=2$, equation~\eqref{eq:weighted} keeps this hole whenever $z_k-2\delta$ is occupied.

For $k=1$, that site is east of the moving origin, where there are no holes. For $k\ge2$, assume the claim for $k-1$. The eastern source for the next state at $z_k-2\delta$, expressed in the old frame, is
\[
 z_k-2\delta+3\e=z_k+(5,-2)=z_{k-1}+\n.
\]
It has weight seven. Its south neighbour is empty from tick $2k-3$ onwards, and its other neighbours have weights greater than two. It sends west. Thus $z_k-2\delta$ is occupied from tick $2k-2$ onwards, in time to preserve $z_k$.
\end{proof}

At tick $t$ the corresponding physical site is $z_k+2t\e$, of label $2t+k$. Choose $k=\min(\ce{t/2},K)$ for $t\ge1$. This proves the lower bound and equality with the whole fibre through tick $2K$. At tick $2K+1$ the set in \eqref{eq:segment} is empty, so the lead is exactly $K$. This completes Theorem~\ref{th:main}.

\subhead{Taking the limits in opposite orders}
Every fixed observation time can be matched by a finite segment, yet no fixed finite segment can match the speed. In particular,
\begin{equation}\label{eq:limits}
 \limsup_{L\to\infty}\limsup_{t\to\infty}\frac{M_L(t)}t
 \ \le\ \frac94\ <\ \frac52
 \ =\ \lim_{t\to\infty}\lim_{L\to\infty}\frac{M_L(t)}t .
\end{equation}
This comparison requires no assumption that a finite segment has a limiting speed.

\subhead{Letting the segment grow with the observation time}
Suppose we choose a fresh length $L(t)$ for each experiment. Combining $8M_L(t)\le18t+3L+3$ with the whole-fibre formula gives
\[
 8\big(\whole(t)-M_{L(t)}(t)\big)\ge 2t-3L(t)-3.
\]
Thus even a growing segment has upper speed at most $9/4$ if $L(t)=o(t)$. To stay within $o(t)$ labels of the whole fibre requires $\liminf L(t)/t\ge 2/3$. For exact agreement at an odd tick $t$, equation~\eqref{eq:segment} gives the stronger and sharp requirement $L(t)\ge t$.
\brk
\section{A front that gets a second wind}\label{sec:record}
It is tempting to replace the lower bound in \eqref{eq:main} by equality. Consider $L=18$. The first nine gains have permanent witnesses. Tick 19 is the first loss relative to the whole fibre. Thirteen ticks later the segment gains another unit.
\begin{figure}[h]
\centering
\includegraphics[width=.98\linewidth]{lead.pdf}
\caption{The lead $M(t)-2t$ for the whole fibre and for eighteen initial holes. Values agree through tick 18. The lead of ten at tick 32 drops to nine before a new hole makes ten a permanent lower bound.}\label{fig:lead}
\end{figure}

\subsection{Why a finite calculation can prove permanence}
Write $i=2t-x$, so a site in the translated frame has coordinates $(-i,y)$. We call $i$ its column, counted westward from the moving origin. There are no holes in negative columns for the segment initial conditions.
\begin{lemma}[Column stabilization]\label{lem:freeze}
The entire column $i\ge0$ is constant from tick $i$ onwards in this frame.
\end{lemma}
\begin{proof}
The input neighbourhood of a target at the next tick lies in the Manhattan ball of radius two about its physical location. In the moving frame the old column and height indices have the form
\begin{equation}\label{eq:stencil}
              (i-a,y+b),\qquad 0\le a\le4,\quad
              |b|\le\min(a,4-a).
\end{equation}
The only input in column $i$ is the old value of the site itself, two cells west of the target. It can affect only the west source. Changing this input to a hole can destroy the default signal and cannot create a replacement at the target. With smaller columns fixed, the new hole bit is a nondecreasing function of the old one. The only possibilities are the two constants and the identity.

Column zero copies itself because every other input is occupied. Suppose all smaller columns are fixed from tick $i-1$. At each height one of the three functions now acts repeatedly. All three are idempotent. The entire column has settled by tick $i$.
\end{proof}
\brk
\subsection{Which columns can set a record?}\label{sec:gaps}
For a site put
\[
 u=i-y,\qquad v=2y-i=\pi(x,y)-2t,\qquad i=2u+v.
\]
The old inputs to a new site have $u$-indices $u-a-b\le u$ by \eqref{eq:stencil}. Hence a prefix $u\le p$ evolves autonomously. Initially $(u,v)=(r,0)$. A hole can increase $v$ by at most one per tick by \eqref{eq:default}.

For $m\ge1$ let $P(m)$ and $I(m)$ be the smallest $u$ and the smallest $i$, respectively, of any hole with $v\ge m$ at any time. Let $T(m)$ be the earliest such time anywhere. A missing minimum is $+\infty$. These extrema need not occur at the same tick.
\begin{proposition}[Spacing and speed]\label{prop:gaps}
For attained levels $m\ge2$ we have
\[
 I(m)=2P(m)+m,\qquad I(m)\ge I(m-1)+5 .
\]
For every finite segment,
\begin{equation}\label{eq:equiv}
        \lim_{t\to\infty} M_L(t)/t=2
        \quad\Longleftrightarrow\quad
        I(m)/m\longrightarrow\infty .
\end{equation}
\end{proposition}
\begin{proof}
Let $p=P(m)$, and let $s$ be the first tick the prefix $u\le p$ reaches $m$. It does so at $p$ with $v=m$, giving the formula for $I(m)$, also valid for $m=1$.

Write $X,Y,Z,T,U$ for the hole bits at $u=p$ and $v=m,m-1,\ldots,m-4$. Subscripts now subtract from $u$. Before the first hit, substitution in \eqref{eq:P}--\eqref{eq:V} gives
\begin{align*}
 X'&=Y\land\neg Z,\\
 Y'&=(Y\lor Z)\land(Y_1\lor\neg Z\lor\neg T),\\
 Z'&=(Z\lor T\lor Y_1)\land(Z_1\lor\neg T\lor\neg U)\land\neg Y_2 .
\end{align*}
Here the old label bound in the prefix is $2t+m-1$. Inputs outside the prefix can be set occupied. When $Y_2=0$ the count test in the third equation reduces to forbidding $T=U=1$ for an occupied southern source.

At tick $s-2$ we have $Y\Rightarrow Z$ and $Y_1\Rightarrow Z_1$ since the next tick has no hit. We need $Y'=1$ and $Z'=0$ to reach $m$ one tick later. Thus $Z=1$ and either $Y_1=1$ or $T=0$. Both first factors of $Z'$ hold, forcing $Y_2=1$. So $P(m-1)\le p-2$, as required.

For any attained $m$ the cone $x-y\ge-3(L-1)$ and Lemma~\ref{lem:freeze} give
\begin{equation}\label{eq:time}
       \frac{3I(m)+m-6(L-1)}4\le T(m)\le I(m).
\end{equation}
Indeed $4t\ge3i+v-6(L-1)$ at every hole, and column $I(m)$ must reach the level by its stabilization time. Finally $D_L(t)/t\to0$ iff $T(m)/m\to\infty$. Apply the first limit at first hits, or take $m=D_L(t)$ along any sequence with $D_L(t)\ge\epsilon t$. Now use \eqref{eq:time}.
\end{proof}
\brk
\section{How far can a finite check see?}\label{sec:cert}
Let $b(i)$ be the greatest height of a hole ever seen in column $i$, with value $-\infty$ for an empty set. Lemma~\ref{lem:freeze} makes $b(i)$ computable by tick $i$. We can also use five known columns to bound all columns beyond the calculation.

\begin{lemma}[Restarting the tilted bound]\label{lem:restart}
Choose $J\ge\max(4,2L-2)$ and put
\[
 Q=2+\max_{J-4\le i\le J}\{5b(i)-3i\}.
\]
When this value is finite, every hole in every column $i>J$ has $q=5y-3i\le Q$ at all ticks.
\end{lemma}
\begin{proof}
There are no initial holes beyond $J$. Repeat the induction \eqref{eq:pair} for $i>J$. For the target itself \eqref{eq:stencil} goes back four columns. The paired site $z-\delta$ is one column farther east, so checking both updates uses no column smaller than $i-5$. The five boundary columns always have weight at most $Q-2$, making the pairing condition there vacuous. This supplies the induction at the boundary.
\end{proof}

Let $R=\max_{0\le i\le J}(2b(i)-i)$. Suppose a column $i_*\le J$ keeps a hole of height $y_*$ with $2y_*-i_*=R$ from tick $a$ through tick $i_*$. It keeps it forever. A larger lead can occur only beyond $J$. Since $2q=5v-i$, such a hole must satisfy
\begin{equation}\label{eq:next}
             i\ge 5(R+1)-2Q,\qquad 4t\ge3i+R+1-6(L-1).
\end{equation}
Let $b$ be one less than the ceiling of the resulting lower bound on $t$.

\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$L$ & $R$ & $(i_*,y_*)$ & $a$ & $b$ & $J$ & $Q$\\
\midrule
1&1&$(1,1)$&1&5902&5097&$-3930$\\
18&10&$(60,35)$&34&5472&5099&$-3636$\\
51&58&$(388,223)$&254&5101&5100&$-3294$\\
127&244&$(1918,1081)$&1319&5074&5099&$-2856$\\
201&302&$(2094,1198)$&1356&4487&5100&$-2384$\\
270&399&$(3161,1780)$&2082&4281&5093&$-2057$\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Computer-assisted conclusion.} Each row gives $D_L(t)=R$ for $a\le t\le b$ and $D_L(t)\ge R$ for all $t\ge a$. The last certified tick need not be the end of a plateau. For $L=1$ the next possible record requires $i\ge7870$ and $t\ge5903$.

For $L=18$ the unique leader at tick 32 is $(x,y)=(6,34)$, in column 58. It gives $M_{18}(32)=74$. The lead at tick 33 is nine. At tick 34 the new witness in column 60 gives ten permanently as a lower bound. Thus even eventual equality in the lower bound of \eqref{eq:main} fails.
\brk
\section{Can a listener tell which sea?}\label{sec:counts}
Return to the twelve line rules and three square classes. Remove a single site in the actual space of each experiment. A listener hears only the number of holes after each tick. How long does it take to identify the space, or even the table up to its spatial symmetries?

\begin{proposition}\label{prop:sound}
The first two reports determine the space. With only one report the earliest successful tick is four. To determine both space and class by tick five, the unique smallest fixed set of ticks is $\{1,3,5\}$. Even all four earlier reports can leave the class ambiguous.
\end{proposition}

\begin{center}\small
\begin{tabular}{@{}ll>{\bfseries\color{sea}}rr>{\bfseries\color{sea}}rr>{\bfseries\color{sea}}r@{}}
\toprule
Space & Exits by count & \textbf{1} & 2 & \textbf{3} & 4 & \textbf{5}\\
\midrule
Line & $(1,-1,-2,2)$ &4&7&10&13&16\\
     & $(1,-2,-1,2)$ &3&5&8&10&12\\
     & $(-1,1,-2,2)$ &4&5&6&8&9\\
     & $(-1,-2,1,2)$ &2&5&8&11&14\\
     & $(-2,1,-1,2)$ &3&4&6&7&9\\
     & $(-2,-1,1,2)$ &2&4&6&8&10\\
     & $(2,-2,-1,1)$ &3&5&7&9&11\\
     & $(2,-1,-2,1)$ &3&6&9&12&14\\
     & $(-2,-1,2,1)$ &2&5&8&11&13\\
     & $(-1,-2,2,1)$ &2&4&6&7&9\\
     & $(-1,2,-2,1)$ &3&4&6&8&10\\
     & $(-2,2,-1,1)$ &3&5&8&9&11\\
\midrule
Plane & $(-2,2,-1,1)$ &4&10&17&24&33\\
      & $(-2,-1,2,1)$ &3&8&14&23&32\\
      & $(-1,-2,2,1)$ &3&7&10&17&24\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Rotate the fourth exit to the east. The count assigned to west then determines the class, since reflection in the horizontal axis can exchange the two remaining exits. This gives the three plane rows.

The rows are obtained by five applications of \eqref{eq:update} as detailed below. The first two columns have disjoint sets of ordered pairs across spaces. The first three individual columns admit common values 3, 7 and 10, respectively. At tick four all line counts are at most 13 and all plane counts at least 17. Number the line rows from the top. Rows 5 and 10 differ only at tick one, rows 7 and 12 only at tick three, and rows 4 and 9 only at tick five. Hence all three bold columns are compulsory. The fifteen triples in them are distinct.
\end{proof}

\noindent In the plane rows the listener counts actual missing sites. A copied line hole would give infinitely many missing sites and would reveal the space immediately.
\brk
\section{Reproducing the results}\label{sec:code}
All checks below run from the root of the series repository. The first command needs only Python 3.10 or later. The second also needs a C++17 compiler. The third uses ReportLab to draw all five figures from the update rule.
\begin{quote}\small
\verb|python -B papers/05/reproduce.py|\\
\verb|python -B papers/05/reproduce.py --full|\\
\verb|python -B papers/05/figures.py|
\end{quote}
The offline explorer \texttt{four.html} lets the reader compare the three starts in Figure~\ref{fig:three} at the same tick. In particular, try ticks 32, 33 and 34 with table $\A$.

\subsection{Small experiments and local identities}
In the finite-hole representation take the affected sources $U=H_t\cup(H_t+\NN)$. Only targets in $U+\varphi(4)$ can lack their default signal. From this candidate set remove the destinations of all occupied sources in $U$ with positive count and every site in $U$ with count zero. A second implementation inspects each target directly. All potentially changed sites lie in the sum of $H_t$ and two copies of $\NN\cup\{0\}$. The two calculations agree on the full hole sets through tick five for all fifteen listening experiments and through tick 40 for the length-18 example.

The quick command compares the ring and torus calculations for all twelve normalized rules and all inputs of lengths five through eight, giving 5,760 tests. It checks \eqref{eq:odd} through tick twelve for the 255 nonempty subsets of eight successive heights. These tests illustrate the general proofs.

For the local calculations we enumerate assignments only to sites that can affect the stated outputs. The layer identities and the diagonal update give 376 direct checks. We also check the two inductions separately. The four relevant relative weights in \eqref{eq:pair} give $36,24,3,3$ assignments after imposing the old pairing wherever both bits are present. For Lemma~\ref{lem:freeze}, hold the other twelve bits fixed and compare the two values of the remaining bit in all $4096$ cases.

\subsection{Long calculations without a periodic boundary}
The full command rebuilds each column table through $i=5100$. At tick $t$ only columns $t\le i\le5100$ need an update. The initial points have $(i,y)=(2r,r)$, and \eqref{eq:default} preserves $|y|\le i$. Together with \eqref{eq:stencil} this makes the stored region exact. We pack 64 successive heights into one word. With one denoting a hole, counts of one, two and three missing neighbours trigger west, north and south from an occupied source. A count of four makes the central site occupied.

We record the peak height, its first time, the final height and the start of the final constant run of that height. For each $L$ we choose the first $J$ minimizing $Q$ over $4500\le J\le5100$. The quick command checks the six certificates from these tables and independently recomputes the first 65 columns for $L=1,18$ and the first 45 for $L=51$.
\brk
\section{Open problems}\label{sec:open}
We keep the table $\A=(-2,2,-1,1)$ and the infinite plane. We first ask for an exact trajectory from a single hole, then for a bound and finally for an asymptotic speed.

\subhead{1. Can a single hole gain a second unit?}
Is $M_1(t)=2t+1$ for every $t\ge1$? Proposition~\ref{prop:permanent} guarantees the first unit. A second one would require $I(2)\ge7870$ and $T(2)\ge5903$. To disprove the formula it suffices to find one further gain, however short its lifetime.

\subhead{2. Does each finite segment have a bounded lead?}
For every fixed $L$, is there a finite $C_L$ such that $M_L(t)\le2t+C_L$ for all $t$? Equivalently, must $I(m)$ be infinite for some $m$? The choice $C_L=\ce{L/2}$ fails even as an eventual bound. The segment of length 127 requires at least 244, although only its first 64 gains are accounted for by the original extreme layers.

\subhead{3. Does the speed always tend to two?}
For every fixed $L$ we have
\[
 2\ \le\ \liminf_{t\to\infty}\frac{M_L(t)}t\
 \le\ \limsup_{t\to\infty}\frac{M_L(t)}t\ \le\ \frac94 .
\]
Are both limits equal to two? A positive answer allows the lead to be unbounded. By Proposition~\ref{prop:gaps} the question is whether $I(m)/m$ tends to infinity. We know $I(1)=1$ and consecutive record columns differ by at least five. This gives $I(m)\ge5m-4$, with equality for every $m\le\ce{L/2}$ by Proposition~\ref{prop:permanent}. A proof must use something that changes after the supply of holes on the original fibre runs out.

\bigskip
\noindent At tick 32 the extra unit in Figure~\ref{fig:three} belongs to a hole that survives only one tick in the moving frame. Two ticks later another hole secures a lead of at least ten forever. The remaining question is how often the sea can repeat that gain.

\end{document}